\documentclass[11pt]{article}
\pdftrailerid{}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[title]{appendix}
\usepackage[citecolor=blue,colorlinks=true,linkcolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Drinfeld cusp forms at prime level split into oldforms and newforms},pdfauthor={Peter Graham}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\F}{\mathbb F}
\newcommand{\GL}{\mathrm{GL}_2}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\diag}{\operatorname{diag}}
\title{Drinfeld cusp forms at prime level split into oldforms and newforms}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 11, 2026}

\begin{document}
\maketitle

\begin{abstract}
At every prime level over \(\F_q[t]\), Drinfeld cusp forms split into
oldforms induced from full level and newforms killed by two trace maps.
Bandini and Valentino conjectured the splitting at level \(t\) and proved
that at any prime \(P\) it is equivalent to excluding full-level Hecke
eigenvalues whose square is \(P^k\) in weight \(k\).
Bandini and Valentino and Dalal and Kumar proved low-dimensional
cases. Dalal proved a level-\(t\) case in odd characteristic.
De Vries bounded the traces of powers of full-level Hecke operators
and showed that failure of the splitting requires an exceptional
eigenvalue of multiplicity divisible by the characteristic. We bound
each eigenvalue directly, including in characteristic two.
The proof uses a degree estimate on cochains on the Bruhat--Tits tree.
Lean verifies the estimate and the injectivity of \(T^2-P^kI\) on those
cochains. The written argument transfers this result via Teitelbaum's
residue map and applies the criterion of Bandini and Valentino.

This work has not yet been reviewed by experts. The proofs, computations, Lean formalization, and text were produced by AI models from OpenAI, Anthropic and Google, working under the author's direction.
\end{abstract}
\medskip

\noindent\textit{MSC 2020.} 11F52, 11F25. \quad
\textit{Keywords.} Drinfeld cusp forms, oldforms, newforms, Hecke operators.

\section{Introduction}

Let \(A=\F_q[t]\), \(K=\F_q(t)\), \(K_\infty=\F_q((1/t))\),
and let \(C_\infty\) be the completed algebraic closure of \(K_\infty\).
Write \(\deg_\infty=-v_\infty\), with \(\deg_\infty t=1\) and
\(\deg_\infty 0=-\infty\). For a monic irreducible \(P\in A\) of degree
\(d\), set \(G=\GL(A)\) and \(\Gamma_0(P)=\{g\in G:g_{21}\in PA\}\).
The space \(S_{k,m}(\Gamma)\) consists of rigid-analytic functions on
\(\Omega=C_\infty\setminus K_\infty\) that vanish at the cusps and
satisfy \(f|_{k,m}g=f\) for \(g\in\Gamma\), of weight \(k\ge0\) and
type \(m\in\mathbb Z/(q-1)\)~\cite[Section 2.1]{dv}.
For \(g\in\GL(K)\) we use an integer lift of \(m\) in
\((f|_{k,m}g)(z)=(\det g)^m(g_{21}z+g_{22})^{-k}f(gz)\).
The maps \(\delta_1 f=f\) and \(\delta_P f=f|_{k,m}\diag(P,1)\)
send full-level forms to level \(P\).
The trace \(\Tr\) sums the slash action over \(\Gamma_0(P)\backslash G\),
and \(\Tr' f=\Tr(f|_{k,m}W_P)\) with
\(W_P=\bigl(\begin{smallmatrix}0&-1\\P&0\end{smallmatrix}\bigr)\).
Both traces map \(S_{k,m}(\Gamma_0(P))\) to \(S_{k,m}(G)\). Define
\[
  S_{k,m}^{\mathrm{old}}(\Gamma_0(P))=\delta_1 S_{k,m}(G)+\delta_P S_{k,m}(G),
  \qquad S_{k,m}^{\mathrm{new}}(\Gamma_0(P))=\ker\Tr\cap\ker\Tr'
\]
as in Bandini and Valentino~\cite[Definition 2.7]{bvprime}.

\begin{theorem}\label{thm:decomposition}
For every prime power \(q\), every monic irreducible \(P\in\F_q[t]\),
and every weight \(k\ge 0\) and type \(m\), there is a direct sum
\[
 S_{k,m}(\Gamma_0(P))=
 S_{k,m}^{\mathrm{old}}(\Gamma_0(P))\oplus
 S_{k,m}^{\mathrm{new}}(\Gamma_0(P)).
\]
\end{theorem}

Classical Atkin--Lehner theory defines the new space as the Petersson
orthogonal complement of the old space. In the Drinfeld setting the
definition uses traces, so the direct sum requires a proof. At higher
levels the analogous direct sum can fail~\cite[Introduction and Section 4.3]{dk}.

Bandini and Valentino posed the level-\(t\) conjecture in
2018~\cite[Conjecture 1.1(3)]{bvlevel}. They proved a criterion at
any prime level~\cite[Theorem 2.8(4) and Corollary 2.10]{bvprime}
and wrote that ``there are no \(\mathfrak p\)-oldforms with such
eigenvalues'' as their expectation~\cite[Remark 2.9]{bvprime}.
De Vries formulates this as a conjecture on the splitting
\cite[Section 5.5]{dv}. Valentino proved the trace criterion with
an auxiliary level coprime to \(P\)~\cite[Theorem 3.15]{valentino}.
Dalal and Kumar posed the general prime-level question explicitly
\cite[Question 4.3(2), with \(\mathfrak m=A\)]{dk}.

Bandini and Valentino settled level \(t\) for blocks of dimension at
most four and when the full-level space is one-dimensional
\cite[Theorem 5.14]{bvlevel}\cite[Theorem 3.2]{bvonedim}.
Dalal and Kumar proved the splitting at every degree-one prime in
full-level dimension at most two, and at every prime in specified
weights and types~\cite[Theorems 4.6--4.7 and Proposition 4.10]{dk}.
In odd characteristic Dalal excluded the negative exceptional
eigenvalue at \(t\) and proved the splitting for even-dimensional
level-\(t\) spaces~\cite[Theorem 1.2 and Corollary 1.4]{dalal}.
Niedbala Giraudin treated level \(t\) for \(q=2\) and weights \(2^u+1\)
\cite[Main Theorem]{ng}.

De Vries's usual Ramanujan bound gives
\(\deg_\infty\Tr((T_P^{\mathrm{BV}})^N)\le Ndk/2\) for \(N\ge1\)
in the Gekeler normalization~\cite[Corollary 4.16]{dvusual}.
He deduced the eigenvalue bound when no eigenvalue is repeated \(p\)
times, where \(p=\operatorname{char}\F_q\)~\cite[Corollary 4.17]{dvusual}.
In the normalization below it reads
\(2\deg_\infty\lambda\le d(k-2)\)~\cite[Remark 2.17]{dvstrong}.
The strong Ramanujan conjecture predicts the smaller upper bound
\(d(k-(q+1))\) at infinity~\cite[Conjecture 5.23]{dv}.
The next theorem improves the usual bound at full level by \(q-1\)
for every eigenvalue.

\begin{theorem}\label{thm:eigenvalue}
Let \(q\) be any prime power, \(P\in\F_q[t]\) monic irreducible of
degree \(d\), \(k\ge2\), and \(m\) any type. On \(S_{k,m}(G)\) use
de Vries's normalization \(T_P=P^{-1}T_P^{\mathrm{BV}}\)~\cite[Definition 2.6 and Remark 2.7(2)]{dv}, where
\[
 T_P^{\mathrm{BV}}f(z)=P^k f(Pz)+\sum_{\substack{b\in A\\\deg b<d}}f((z+b)/P).
\]
Every eigenvalue \(\lambda\in C_\infty\) of \(T_P\) satisfies
\(2\deg_\infty\lambda\le d(k-2)-(q-1)\).
\end{theorem}

Bandini and Valentino's criterion says that the splitting holds exactly
when \(T_P^{\mathrm{BV}}\) has no exceptional eigenvalue, meaning a
\(\mu\) with \(\mu^2=P^k\)~\cite[Theorem 2.8(4) and Corollary 2.10]{bvprime}.
Theorem~\ref{thm:eigenvalue} gives
\(2\deg_\infty\mu\le dk-(q-1)<dk=\deg_\infty P^k\).

\paragraph{What the eigenvalue bound adds.}
De Vries showed that failure of the splitting forces an exceptional
eigenvalue whose multiplicity is a positive multiple of \(p\).
In particular the splitting holds when the full-level dimension is
less than \(p\), and also in dimension \(p\) for type \(1\)
\cite[Theorem 5.21 and Corollary 5.22]{dv}. He also proved the strong
bound for all power traces~\cite[Theorem 1.1]{dvstrong}. A trace of a power
counts each eigenvalue with its algebraic multiplicity, so eigenvalues
of multiplicity divisible by \(p\) disappear from every power trace
\cite[Remark 2.18]{dvstrong}. When no such multiplicity occurs, the
trace bound gives the corresponding eigenvalue bound
\cite[Proposition 5.18 and Remark 5.24]{dv}.
Theorem~\ref{thm:eigenvalue} bounds each eigenvalue directly, closing the
remaining case including in characteristic two.

\paragraph{Proof overview.}
Teitelbaum's residue map embeds full-level cusp forms into cochains on
the Bruhat--Tits tree and intertwines the Hecke action. The size \(M(c)\)
takes the maximum over edge endpoints of a doubled degree in local
coordinates, adjusted by \((q-1)\) times the height on the quotient ray.
The main estimate is \(M(Tc)\le M(c)+dk-(q-1)\) for the cochain operator
\(T\) in Bandini and Valentino's normalization. Its diagonal term
moves up \(d\) steps, saving \(d(q-1)\) in the estimate.
Grouping the translated terms gives finite-field power sums whose
low-degree terms cancel. At height zero the grouping alone gives no
saving. There a change of matrix representative makes the cancellation
effective. Two applications of the estimate give a strict inequality
against multiplication by \(P^k\), which increases \(M\) by \(2dk\).

\section{Tree cochains and Hecke operators}\label{sec:cochains}

Assume \(k=n+2\) with \(n\ge 0\). Let \(V\) be the \(C_\infty\)-linear dual
of the space of homogeneous polynomials \(Q(X,Y)\) of degree \(n\).
For \(g\in\GL(K)\) set
\[
 (\rho(g)\omega)(Q)=(\det g)^{1-m}\omega(Q\circ g).
\]
Here \(g\) acts on the column \((X,Y)^{\mathsf T}\). In particular,
\(\rho(\alpha I)=\alpha^{k-2m}I\). Write \(u(b)=
\bigl(\begin{smallmatrix}1&b\\0&1\end{smallmatrix}\bigr)\).

Use the Bruhat--Tits tree of homothety classes of lattices over
\(\mathcal O_\infty=\F_q[[1/t]]\). The standard vertex is \(v_0\),
\(v_r=g_rv_0\) with \(g_r=\diag(t^r,1)\) for \(r\ge0\), and
\(e_r\) is the oriented edge from \(v_r\) to \(v_{r+1}\).
These vertices and edges form the quotient ray for \(G\)
\cite[Chapter II, Section 1.6, Proposition 3 and its corollary]{serre}.
The height \(h(v)\) is the unique \(r\) such that \(v\in Gv_r\).
The stabilizers in \(\GL(K_\infty)\) are
\[
 \operatorname{Stab}(v_0)=K_\infty^\times\GL(\mathcal O_\infty),\qquad
 \operatorname{Stab}(e_0)=K_\infty^\times
 \{U\in\GL(\mathcal O_\infty):U_{21}\in t^{-1}\mathcal O_\infty\}.
\]
Appendix~\ref{app:cochains} gives the rational representatives and
the details of the residue and Hecke actions.

Let \(\mathcal C\) consist of \(V\)-valued edge cochains \(c\) with
\(c(ge)=\rho(g)c(e)\) for \(g\in G\), \(c(\bar e)=-c(e)\) for the
reversed edge \(\bar e\), and \(c(e_r)=0\) for all sufficiently large
\(r\). These conditions define \(\mathcal C\) on the completed tree, using rational
matrices to represent its edges.

The map \((Rf)(e)(Q)=\Res_e f(z)Q(z,1)\,dz\) embeds
\(S_{k,m}(G)\) in \(\mathcal C\) by Teitelbaum's residue theorem
\cite[Theorem 16]{teitelbaum} and the support argument in
Appendix~\ref{app:cochains}. For \(g\in\GL(K)\) the change of variables
in the residue gives
\begin{equation}\label{eq:residue}
 R(f|_{k,m}g)(e)=\rho(g^{-1})(Rf)(ge).
\end{equation}
For \(B_d=\{b\in A:\deg b<d\}\), write
\[
 \gamma_\infty=\diag(P,1),\qquad
 \gamma_b=\begin{pmatrix}1&b\\0&P\end{pmatrix}\quad(b\in B_d).
\]
These matrices express \(T_P^{\mathrm{BV}}\) as
\(P^{k-m}\sum_\gamma |_{k,m}\gamma\)~\cite[Equation (3)]{bvprime}.
By~\eqref{eq:residue}, \(R T_P^{\mathrm{BV}}=T R\) for
\begin{equation}\label{eq:hecke}
 (Tc)(e)=P^{k-m}\sum_\gamma \rho(\gamma^{-1})c(\gamma e).
\end{equation}
The operator preserves \(\mathcal C\) by the double-coset and support
arguments in Appendix~\ref{app:cochains}. We use the height estimates
\begin{equation}\label{eq:drop}
 h(\gamma_b v_r)\ge r-d,\qquad h(\gamma_\infty v_r)=r+d,
\end{equation}
also proved there.

\section{The cochain estimate}

For \(\omega\in V\) use coordinates \(\omega_i=\omega(X^iY^{n-i})\).
Define
\[
 N_{gv_0}(\omega)=(k-2m)\deg_\infty\det g+
       2\max_i\deg_\infty\bigl(\rho(g^{-1})\omega\bigr)_i .
\]
The value is unchanged by a scalar in \(g\), by the formula for
\(\rho(\alpha I)\), and by the integral stabilizer, since its action
and inverse are integral. The functions \(N_v\) satisfy the ultrametric inequality
and increase by \(2\deg_\infty a\) upon multiplication by
\(a\in C_\infty^\times\). Set
\[
 M(c)=\max_{r\ge0,\ v\in\partial e_r}
           \bigl(N_v(c(e_r))+(q-1)h(v)\bigr).
\]
It is finite for \(c\ne0\), and \(M(0)=-\infty\).
The same maximum can be taken over all edges and their endpoints,
since \(N_{gv}(\rho(g)\omega)=N_v(\omega)\) for \(g\in G\)
by \(\deg_\infty\det g=0\), and signs preserve degree.
The Hecke sum has one up term \(\gamma_\infty\) and the remaining
terms \(\gamma_b\), which we call down terms. For each \(\gamma\),
\begin{equation}\label{eq:transport}
 N_v\bigl(P^{k-m}\rho(\gamma^{-1})\omega\bigr)
    =dk+N_{\gamma v}(\omega).
\end{equation}
Indeed \(N_{\gamma v}(\omega)\) uses the same transformed coefficient
vector and its determinant term increases by \(d(k-2m)\);
the scalar \(P^{k-m}\) contributes \(2d(k-m)\).

\begin{lemma}\label{lem:contraction}
For \(c\in\mathcal C\),
\[
 M(Tc)\le M(c)+dk-(q-1).
\]
\end{lemma}

\begin{proof}
The \(\gamma_\infty\) term of~\eqref{eq:hecke} gains \(dk\)
in~\eqref{eq:transport} and loses \(d(q-1)\) in the height term
by~\eqref{eq:drop}. For the down terms fix \(e_j\) and an endpoint
\(v_r\), where \(r=j\) or \(j+1\). Take \(s=\min(j,d-1)\) and
partition \(B_d\) into cosets of \(\{\beta\in A:\deg\beta\le s\}\).
The matrices \(u(\beta)\) for this subspace fix \(e_j\), since
\(g_j^{-1}u(\beta)g_j=u(t^{-j}\beta)\) fixes \(e_0\).
As \(\gamma_{b+\beta}=\gamma_b u(\beta)\), the coset contribution is
\(\sum_\beta\rho(u(-\beta))\omega\) with
\(\omega=P^{k-m}\rho(\gamma_b^{-1})c(\gamma_b e_j)\).

At \(v_r\) use \(g_r^{-1}u(-\beta)g_r=u(-t^{-r}\beta)\).
The binomial expansion
\[
 (X-t^{-r}\beta Y)^iY^{n-i}
 =\sum_{N=0}^i\binom{i}{N}(-t^{-r}\beta)^N X^{i-N}Y^{n-i+N}
\]
shows that the matrix coefficients after summation are linear
combinations over \(\F_q\) of \(t^{-rN}S_N\), where
\(S_N=\sum_{\deg\beta\le s}(-\beta)^N\).
Expand in the \(s+1\) coefficients of \(\beta\). The finite-field
power sum requires each exponent to be a positive multiple of
\(q-1\) in every surviving term. Hence if \(S_N\ne 0\),
\[
 N\ge(s+1)(q-1),\qquad
 2\deg_\infty S_N\le2sN-s(s+1)(q-1).
\]
The second estimate uses the fact that the coefficient of \(t^i\)
must have exponent at least \(q-1\), and summing the losses
\(s-i\) gives \(s(s+1)/2\).
Since \(r\ge s\), the ultrametric inequality gives
\[
 N_{v_r}\Bigl(\sum_\beta\rho(u(-\beta))\omega\Bigr)
 \le N_{v_r}(\omega)-(q-1)\bigl(s(s+1)+2(r-s)(s+1)\bigr).
\]
Set \(r'=h(\gamma_b v_r)\). The shifted edge and its endpoint give
\(N_{\gamma_b v_r}(c(\gamma_b e_j))+(q-1)r'\le M(c)\).
By~\eqref{eq:transport}, the total increase over \(M(c)+dk\) is at
most \((q-1)\) times
\[
 r-r'-s(s+1)-2(r-s)(s+1).
\]
This integer is at most \(-1\), except possibly for \(r=s=r'=0\).
For \(r=s\) it is at most \(-r'-s^2\); for \(r=s+1\) it is at
most \(-(s+1)^2\). For \(r\ge s+2\) one has \(s=d-1\), and
\(r-r'\le d=s+1\) suffices.

Appendix~\ref{app:heightzero} handles \(j=r=s=r'=0\).
Taking the maximum over all cosets, the up term and all endpoints
finishes the proof.
\end{proof}

\section{Exceptional eigenvalues and the trace criterion}

For any nonzero \(c\in\mathcal C\), iterating
Lemma~\ref{lem:contraction} gives \(M(T^2c)\le M(c)+2dk-2(q-1)\).
On the other hand \(M(P^k c)=M(c)+2dk\). This proves
\(\ker(T^2-P^k I)=0\). The residue map is injective and intertwines the
operators by~\eqref{eq:residue}--\eqref{eq:hecke}, so the full-level
cusp form operator also satisfies
\[
 \ker\bigl((T_P^{\mathrm{BV}})^2-P^kI\bigr)=0.
\]
This argument uses the square relation directly and works in
characteristic two.

Bandini and Valentino's Theorem 2.8(4) says that the splitting is
equivalent to bijectivity of \(D=I-P^{k-2m}(\delta_1\Tr')^2\) on
\(S_{k,m}(\Gamma_0(P))\)~\cite{bvprime}. This extends their level-\(t\)
criterion~\cite[Theorem 5.1]{bvlevel}. Valentino gives a proof with an
auxiliary level~\cite[Theorem 3.15]{valentino}.
Since \(\ker D\subseteq\operatorname{im}\delta_1\) and
\[
 (\delta_1\Tr')^2\delta_1=P^{2m-2k}\delta_1(T_P^{\mathrm{BV}})^2,
\]
the kernel is the \(\delta_1\)-image of the full-level square kernel.
Equivalently, Corollary 2.10 says that splitting holds precisely
when \(T_P^{\mathrm{BV}}\) has no eigenvalue with square \(P^k\).
The square kernel vanishes, so \(D\) is bijective by finite
dimensionality. For \(k<2\), Gekeler's graded-ring description gives
\(S_{k,m}(G)=0\)~\cite[Theorem 5.13]{gekeler}\cite[Theorem 2.3]{dv}.
The old space is zero, both traces vanish, and the new space is
all of \(S_{k,m}(\Gamma_0(P))\). This proves Theorem~\ref{thm:decomposition}.

If \(Tc=\mu c\) with \(c\ne0\), Lemma~\ref{lem:contraction} gives
\(2\deg_\infty\mu\le dk-(q-1)\). The residue of an eigenform of \(T_P\)
with eigenvalue \(\lambda\) is a nonzero cochain with \(\mu=P\lambda\).
Subtract \(2d\) to obtain Theorem~\ref{thm:eigenvalue}.

\begin{remark}
Taking \(P=t\) gives the original conjecture. At every degree-one
prime the bound is \(k-(q+1)\) in doubled degree. This gives the
upper inequality for the degree at infinity in de Vries's strong
Ramanujan conjecture~\cite[Conjecture 5.23]{dv} for all multiplicities,
including those left open by his trace bound~\cite[Remark 2.18]{dvstrong}.
Gekeler's cusp form \(h\) of weight \(q+1\) and type \(1\) has
normalized eigenvalue \(1\) and attains equality at degree one
\cite[Proposition 2.9 and Theorem 2.10]{dv}.
For \(d\ge2\) the bound is weaker than the conjectured upper bound
\(d(k-(q+1))\) by \((d-1)(q-1)\). The strong power-trace bound
gives the conjectured upper inequality for eigenvalues of multiplicity
prime to \(p\): keep only those eigenvalues with their multiplicities
reduced modulo \(p\), which preserves every power trace, and apply
\cite[Proposition 5.18]{dv} to this spectrum.
\end{remark}

\section*{Formal verification}

The Lean theorem \texttt{claimNoExceptionalSquare} quantifies over
finite fields \(\F_q\), monic irreducibles \(P\), \(n\ge0\), integer
types \(m\), and field extensions of \(K\) equipped with a degree
extending \(\deg_\infty\). It states that a finitely supported,
equivariant, antisymmetric cochain \(c\) on rational edge representatives
is zero if \(T^2c=P^{n+2}c\) on every representative. Lean also
checks the orbit reductions over \(K\), preservation of the cochain
space by \(T\), Lemma~\ref{lem:contraction}, and the eigenvalue bounds
in both normalizations. The accompanying Lean guide gives the replay
procedure and the axiom checks.

The written proof identifies rational representatives with the completed
lattice tree using density and Serre's lattice description. It cites
Teitelbaum for the residue map, verifies finite support and
Equation~\eqref{eq:residue}, and uses Gekeler's graded-ring description
and the trace criterion of Bandini and Valentino
\cite[Theorem 2.8(4) and Corollary 2.10]{bvprime}. These analytic and
trace steps lie outside the Lean development.

\paragraph{Acknowledgments.}
The proof uses Ernst-Ulrich Gekeler's description of the full-level
graded ring. We thank the contributors to Lean and Mathlib.

\begin{appendices}
\section{Cancellation at height zero}\label{app:heightzero}

We bound the coset contribution in Lemma~\ref{lem:contraction} for
\(j=r=s=r'=0\), where \(a\in\F_q\) indexes the translations.
Because the quotient is a ray, an edge starting at height zero has
its target at height one. Choose \(g\in G\) with
\(\gamma_b e_0=g e_0\). Thus \(\gamma_b=g\alpha U\), where
\(U\) is in the integral stabilizer of \(e_0\) and
\(\alpha\in K^\times\). The determinant gives \(d=2\epsilon\),
where \(\epsilon=\deg_\infty\alpha\) is an integer. The polynomial matrix
\(H=P\gamma_b^{-1}g\) is \(P\alpha^{-1}U^{-1}\).
Its diagonal entries have degree \(\epsilon\); the upper-right entry has
degree at most \(\epsilon\), and the lower-left entry has degree at most \(\epsilon-1\).
The diagonal assertion follows from reduction of \(U^{-1}\) modulo
\(1/t\), which is upper triangular and invertible.

Right multiplication by \(u(\kappa_0)\) for a constant \(\kappa_0\) leaves the
action of \(H\) on \(c(e_0)\) unchanged. Choose \(\kappa_0\) so the new
upper-right entry has degree at most \(\epsilon-1\), and call the resulting
entries \(a',b',c',d'\) in row order. Let \(\kappa_1\) be the ratio
of the leading coefficients of \(d'\) and \(a'\). For each
\(a\in\F_q\) the matrix
\[
 H(a)=u(-a)H u(\kappa_0)u(\kappa_1 a)
  =\begin{pmatrix}
     a'-a c' & b'+a(\kappa_1 a'-d')-\kappa_1 a^2c'\\
     c' & d'+\kappa_1 a c'
   \end{pmatrix}
\]
acts on \(c(e_0)\) as \(u(-a)H\) does. The choice of \(\kappa_1\)
makes the coefficient of \(a\) in the upper-right entry have degree
at most \(\epsilon-1\). In these polynomial entries every monomial \(t^i a^\ell\) satisfies \(2i+\ell\le
2\epsilon=d\). Each entry of the degree \(n\) substitution matrix
therefore has \(2i+\ell\le dn\). Summation over \(a\) requires \(\ell\ge q-1\)
on all surviving terms and results in doubled degree at most
\(dn-(q-1)\).

The coset contribution is \(P^{k-m}\sum_a
\rho(P^{-1}H(a))c(e_0)\). In \(\rho(H(a))\) the determinant is
\(P\det g\). With the scalar action of \(P^{-1}I\), the entire
prefactor of the substitution sum becomes \(P(\det g)^{1-m}\).
Its doubled degree is \(2d\). Since the endpoint here is \(v_0\),
the contribution is bounded by
\(N_{v_0}(c(e_0))+2d+dn-(q-1)\), as required.

\section{The residue cochains and the Hecke action}\label{app:cochains}

The stabilizers in Section~\ref{sec:cochains} follow by preserving the
standard lattice and, for the edge, the line defined by the first
basis vector in its reduction modulo \(1/t\)
\cite[Chapter II, Sections 1.1 and 1.3]{serre}.
Every vertex and oriented edge has a representative in \(\GL(K)\)
by density and the openness of the stabilizers in \(\GL(K_\infty)\).
A scalar in either stabilizer is a power of \(t\) times an integral
unit, which can be absorbed by the integral matrix. The rational
matrix \(\bigl(\begin{smallmatrix}0&t\\1&0\end{smallmatrix}\bigr)\)
reverses \(e_0\). Equivariance on stabilizers therefore lets the
cochains on rational representatives descend to edges.

Teitelbaum's theorem gives injectivity and harmonicity on restriction to
a determinant-one principal congruence subgroup, where the type factor
is trivial. Reversing an annulus orientation gives the sign on reversal.
For \(g\in\GL(K)\), substitute \(w=gz\) in the residue of the slashed
form. If \((c',d')\) is the bottom row of \(g^{-1}\), then
\(g_{21}z+g_{22}=(c'w+d')^{-1}\) and
\(dz=(\det g)^{-1}(c'w+d')^{-2}\,dw\).
Since \(Q\) has degree \(k-2\), homogeneity cancels
\((c'w+d')^{k-2}\) and gives~\eqref{eq:residue}.
In particular \(Rf\) is \(G\)-equivariant.

For \(r>0\) the incoming edges at \(v_r\) other than \(\bar e_r\)
are \(u(a t^r)e_{r-1}\) for \(a\in\F_q\), by the lattice
description of adjacent vertices. Harmonicity gives
\[
 (Rf)(e_r)=\sum_{a\in\F_q}\rho(u(a t^r))(Rf)(e_{r-1}).
\]
Iterating, each coordinate is a sum over \(r\) field variables of
a polynomial of total degree at most \(n\), since upper unipotents
add their parameters. The field sum of \(a^j\) vanishes unless \(j>0\)
and \(q-1\mid j\). A surviving monomial has degree at least
\(r(q-1)\), so \(Rf\) has finite support on the ray.

For the Hecke action, the row modules of integral matrices of
determinant a unit times \(P\) are inverse images of lines in
\((A/PA)^2\). They contain \(PA^2\) by the adjugate identity and have
rank one modulo \(P\). Each line occurs once among the row modules
of the displayed representatives. Matrices with identical row modules
differ by left multiplication by \(G\). Right multiplication by \(G\)
permutes their classes, giving equivariance of \(Tc\). Antisymmetry
is preserved term by term.

Finally, for \(x\in\GL(K)\) put
\(s(x)=\min_{0\ne a\in A^2}\max_i\deg_\infty((ax)_i)\) with \(a\)
a row vector. Write \(x=gg_h\alpha U\), where \(g\in G\),
\(h=h(xv_0)\), \(\alpha\in K^\times\), and \(U\) is integral with
integral inverse. Left multiplication by \(G\) preserves the row set,
right multiplication by \(U\) preserves the coordinate maximum degree,
and \(s(g_h)=0\). Thus \(s(x)=\deg_\infty\alpha\) and
\(h(xv_0)=\deg_\infty\det x-2s(x)\).
The second row of \(\gamma_b g_r\) gives \(s(\gamma_b g_r)\le d\).
Also \(P/t^d\) is a unit at infinity, giving
\(h(\gamma_\infty v_r)=r+d\).
This proves~\eqref{eq:drop}, so both endpoints of every \(\gamma e_r\)
tend to infinity in the quotient as \(r\) grows. In particular
\(Tc(e_r)\) eventually vanishes.
\end{appendices}

\end{document}